\documentclass[11pt]{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Improved bounds for the no-three-in-line problem\\in three-dimensional grids}
\author{Umit Kaan Usta}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct 117 points in the $9\times9\times9$ integer grid with no
three collinear, improving the published lower bound of 116. We also
prove upper bounds of 158, 198 and 239 for cubes of side 9, 10 and 11,
respectively. We enumerate full planar layers and test whether they can
occur at equally spaced heights. Three such layers are impossible at
side nine. At sides ten and eleven we exclude four by matching overlapping
triples. We formalize the bounds in Lean 4.
\end{abstract}

\section{Results}
Let $a(n)$ be the largest cardinality of a subset of
$G_n=\{0,\ldots,n-1\}^3$ containing no three distinct points on a
common real line. The problem is recorded as OEIS A399138 \cite{oeis}.
The asymptotic order $a(n)=\Theta(n^2)$ is due to P\'or and Wood
\cite{pw}. Kudriashov \cite{kud} determined the exact values
$1,8,16,28,40,64$ for the first six cubes and exhibited sets of sizes
116, 138 and 164 at sides nine through eleven \cite{witness}.

\begin{theorem}
For the three cubes we have
\[
117\le a(9)\le158,\quad 138\le a(10)\le198,\quad
164\le a(11)\le239.
\]
\end{theorem}

The new construction concerns side nine. At ten and eleven our examples
reproduce the known lower bounds. The coordinate lists for those two
examples are in \cite{code}. We verify them by the same cross-product
test as in Section~2. Each upper bound improves on the
elementary count $2n^2$ obtained by partitioning the cube into $n^2$
parallel lines. We found no earlier improvements on that count for
these three sizes in the sources consulted.

The two parts of the argument are independent. We impose a reflection
to find the 117 points. The upper bounds allow arbitrary placements.
Our use of full layers builds on computations for smaller cubes by
Kudriashov \cite{seven} and Lee \cite{lee}.
\newpage
\section{The 117-point set}

Table~\ref{tab:w} gives the entire construction. In the entry at
$(x,y)$ each digit denotes a separate value of $z$. For example,
the first entry gives $(0,0,2)$ and $(0,0,8)$. A dash denotes the
empty set.

\begin{table}[h]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{c|ccccccccc|r}
$x\backslash y$ &0&1&2&3&4&5&6&7&8&Size\\ \hline
0&28&15&35&67&13&46&08&47&2&17\\
1&4&26&27&0&8&13&67&03&15&15\\
2&25&02&--&08&--&13&78&13&57&14\\
3&13&67&7&5&--&8&0&08&12&12\\
4&56&0&8&8&--&--&2&--&07&8\\
5&1&--&01&5&04&--&--&68&46&10\\
6&3&35&01&7&0&78&1&26&46&14\\
7&4&17&--&12&8&02&35&57&03&14\\
8&6&34&68&14&57&27&3&5&--&13\\
\hline
\end{tabular}
\caption{The occupied heights $z$ above each $(x,y)$ in $G_9$.}
\label{tab:w}
\end{table}

The row totals sum to 117. For each of the ${117\choose3}=260130$
unordered triples $p,q,r$ we check by integer arithmetic that
\[
(q-p)\times(r-p)\ne(0,0,0).
\]
In particular the test includes triples with unequal spacings.
The kernel check described in Section~4 verifies the table independently
of the search.

\subsection*{Finding the set}
The reflection $(x,y,z)\mapsto(x,8-z,8-y)$ partitions $G_9$ into
81 fixed points and 324 pairs. The set in the table contains 13
fixed points and 52 pairs. For example, the reflection exchanges
$(0,0,2)$ and $(0,6,8)$ and fixes $(0,0,8)$.

Kudriashov searched the symmetry classes of the cube using constraint
programming \cite{witness}. We used Nishida's 74-point construction at side seven
\cite{nishida} as a benchmark while tuning our search. We used simulated
annealing on the orbits.
A move inserts an unselected orbit, removing selected orbits until
every affected line again holds at most two points. If the net change
in size is $\Delta$, the acceptance probability at temperature $T>0$
is $\min(1,\exp(\Delta/T))$. Thus a temporary loss can free several
lines for subsequent moves. The search found the set in the table but
does not exclude a set of size 118.

\newpage
\section{Full layers at equally spaced heights}
A layer at height $x$ is the set of pairs $(y,z)$ for which
$(x,y,z)$ is selected. It has at most $2n$ points, since each of its
$n$ rows has at most two. Call it full if equality holds.

For planar sets $A,C$, write $M(A,C)$ for the set of midpoints
$(u+v)/2$, with $u\in A$ and $v\in C$, having both coordinates
integral. If $A,B,C$ occur at heights $x,x+d,x+2d$ with $d>0$, then
\[
 B\cap M(A,C)=\emptyset.
\]
Indeed an occupied midpoint gives a collinear triple in the cube.
This necessary condition suffices for the exclusions below.

\begin{lemma}
In $G_9$ no three full layers occur at equally spaced heights.
In $G_{10}$ and $G_{11}$ no four full layers occur at equally spaced heights.
\end{lemma}

\noindent\textit{Finite proof.}
A full board is a planar $n\times n$ configuration of $2n$ points
with no three collinear. Enumerate these boards in row order. In each row choose two available
columns $i<j$. After inserting a point, delete from consideration the
other cells on lines through it and each earlier point. Abandon a
branch if a remaining row has fewer than two available cells.
Every legal full board survives along the branch that chooses its
two columns in each row. Otherwise a deleted point of that board
would be collinear with two of its other points.

For each ordered pair of outer boards $A,C$ (allowing $A=C$), form the bit mask of
$M(A,C)$. Retain the triple $(A,B,C)$ exactly when the mask has zero
intersection with the mask of $B$. The enumeration gives
\[
\begin{array}{c|r|r}
 n & \mbox{full boards} & \mbox{retained ordered triples}\\ \hline
 9 & 368 & 0\\
10 & 1135 & 32\\
11 & 1120 & 24
\end{array}
\]
At nine the empty list proves the claim. At ten and eleven compare
each retained triple with every retained triple, including itself.
There is no match of the form $(A,B,C),(B,C,D)$. Four full layers
in arithmetic progression would give such a match. The checks retain
the orientation of every board throughout. \hfill\textit{QED}

\subsection*{Counting the missing points}
Let $r_k(n)$ be the largest size of a subset of $\{0,\ldots,n-1\}$
containing no arithmetic progression of length $k$ with positive step.
If $k$ equally spaced full layers are impossible, the set of full
heights has size at most $r_k(n)$. Every other height costs at least
one point, so
\[
 a(n)\le 2n^2-n+r_k(n).
\]
At side nine, every six-element subset of $\{0,\ldots,8\}$ contains
a three-term arithmetic progression. This small finite fact can be
checked by examining the 84 subsets. The lemma therefore leaves at
most five full layers and gives $5\cdot18+4\cdot17=158$.

At ten each of the disjoint blocks of heights 0 through 3 and 4
through 7 must have a nonfull layer. Hence at most $200-2=198$
points fit. At eleven every one of the eight consecutive blocks
of four heights must contain a nonfull layer. Each height belongs
to at most four blocks. If only two heights were nonfull, each
would have to cover four blocks without overlap, forcing heights
3 and 7. Then $0,2,4,6$ would all be full, contradicting the lemma.
This gives $242-3=239$, completing the upper bounds.

The counting step alone cannot improve these bounds. For $n=9,10,11$,
respectively, the sets
\[
 \{0,2,3,7,8\},\quad \{0,1,2,4,5,7,8,9\},\quad \{1,2,3,5,6,8,9,10\}
\]
avoid the forbidden progressions and attain the indicated limits on
the number of full heights. Whether such heights can actually support
full boards is a separate geometric question.

\section{Verification and availability}
The repository \cite{code} contains the point sets, search code and
Lean 4.24.0 proofs. The five witness checks for sides seven through
eleven use \texttt{decide +kernel}. For the upper bounds Lean proves
coverage of the enumeration, the midpoint implication and the counting
steps. The finite tests use \texttt{native\_decide}, which additionally
trusts the Lean compiler and runtime. Neither part uses Mathlib or
\texttt{sorry}. Run \texttt{sh lean/check.sh all} to replay the proofs.

\paragraph{AI disclosure.}
The author led the project and proposed annealing.
Claude wrote and ran the original search and prepared the proof of
the 117-point construction. OpenAI Codex developed the layer proofs,
formalized the other witnesses and drafted this manuscript.

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{8}
\setlength{\itemsep}{1pt}
\bibitem{oeis} OEIS Foundation, A399138, \texttt{oeis.org/A399138}.
\bibitem{pw} A. P\'or and D. R. Wood, No-Three-in-Line-in-3D,
\textit{Algorithmica} 47 (2007), 481--488.
\bibitem{kud} A. Kudriashov, Certified computations on no-three-in-line
problems: exact values and witnesses in the cube, and the Guy-Kelly count
in the plane, arXiv:2609.25133 (2026).
\bibitem{seven} A. Kudriashov, \texttt{github.com/iwasborninbali/oeis-A399138}.
\bibitem{lee} J. Lee, Upper bounds for no-three-in-line sets in two cubic
grids, \texttt{github.com/jaewoolee013/A399138-upper-bounds} (2026).
\bibitem{witness} A. Kudriashov, \texttt{github.com/iwasborninbali/a399138-witnesses}.
\bibitem{nishida} N. Nishida, Computer-verified results on the binary rank
of Kronecker powers and on point sets with no three collinear in the
$7\times7\times7$ grid, arXiv:2612.00585 (2026).
\bibitem{code} U. K. Usta, \texttt{github.com/umitkaanusta/no-three-in-cube},
revision \texttt{543976e} (2026).
\end{thebibliography}
\end{document}